\documentclass[11pt,letterpaper]{article}
\usepackage[margin=0.9in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Circuits and replica correlations in finite Gaussian Ising systems},pdfauthor={Yan Ru Pei},pdfkeywords={Ising spin glass, replica overlap, binary matroid, minimal codeword, Gaussian surface measure}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F_2}
\newcommand{\R}{\mathbb R}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\title{Circuits and replica correlations in finite Gaussian Ising systems}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 14, 2026\\[4pt]\small\href{https://doi.org/10.5281/zenodo.25218425}{https://doi.org/10.5281/zenodo.25218425}}

\begin{document}
\maketitle
\begin{abstract}
Consider two independent thermal replicas at the same disorder in a finite Ising system with spanning parity interactions and independent centered Gaussian couplings of positive variance. We take the covariance of two parity products across replicas under the joint law of disorder and spins. Add the two parities as marked columns of the binary interaction matrix. The covariance is strictly positive at all sufficiently high and all sufficiently low positive temperatures exactly when a circuit contains both marks. Otherwise it vanishes at every temperature. The leading high-temperature coefficient counts shortest such circuits with variance weights. The low-temperature coefficient is a Gaussian surface integral over ties between ground states that differ on both parities. For free zero-field spins on a connected graph and two nonempty even vertex sets, the criterion asks for a cut with connected sides, each containing an odd number of vertices from each set.
\end{abstract}

\section{Two replicas at common disorder}

For a spin product, squaring its thermal mean measures how often two replicas agree on its sign. When does agreement on one product predict agreement on a second, after averaging over disorder? A common interaction can create dependence even if the two products use disjoint spins. Conversely, the dependence can vanish despite many paths joining the spins. We give a criterion at both ends of the temperature range that also covers interactions of arbitrary order.

Let $V=\F^n$, $n\ge 1$, and write $\chi_a(x)=(-1)^{a\cdot x}$ for $a,x\in V$. A finite labelled family $(v_e)_{e\in E}$ spans $V$. Repetitions are allowed. Let $G=(G_e)_{e\in E}$ be standard Gaussian in $\R^E$, and fix $\sigma_e>0$. For inverse temperature $\beta>0$, give every $x\in V$ probability
\[
 p_x(G)=\frac{\exp(\beta G\cdot s_x)}{\sum_{y\in V}\exp(\beta G\cdot s_y)},
 \qquad s_x=(\sigma_e\chi_{v_e}(x))_{e\in E}.
\]
Thus the couplings have variances $\sigma_e^2$. Given $G$, draw $X,Y$ independently from this law and put $R_a=\chi_a(X)\chi_a(Y)$. With brackets for a thermal mean at fixed disorder, define
\begin{equation}\label{eq:gap}
 Q(a)=\E R_a=\E_G\langle\chi_a\rangle_G^2,\qquad
 \Delta(a,b)=\operatorname{Cov}(R_a,R_b)=Q(a+b)-Q(a)Q(b).
\end{equation}
In particular, the last product uses two separate disorder averages.

There are several related correlation questions. The pressure derivatives of Contucci and Lebowitz \cite[Eq.~(3.34) in the preprint]{CL} weight a thermal covariance by random couplings. On the Nishimori line, Morita, Nishimori and Contucci \cite[Eqs.~(6), (8)]{MNC} express a response as a multiple of a mean squared thermal covariance. Macris \cite[Sec.~IV, Eq.~(9) in the preprint]{Mac} applies the resulting monotonicity to codes with Gaussian checks of equal mean and variance. Here the means are zero, and the covariance in \eqref{eq:gap} is taken after drawing both the disorder and the replicas. At low temperature Ritort and Sales \cite[Sec.~3, Eq.~(4)]{RS} retain the lowest excitation in their analysis of order-parameter fluctuations. We sum over pairs of states and control the error from all competing states.

A \emph{circuit} of labelled binary columns is an inclusion-minimal nonempty set whose sum is zero. Add distinct labels $A,B$ with columns $a,b\ne0$ to the interaction family, even when $a=b$ or the same values already occur. The marks carry no couplings. When $a=0$ or $b=0$, one observable is constant and the covariance is zero.

\begin{theorem}\label{thm:main}
If no circuit contains both $A$ and $B$, then $\Delta(a,b)=0$ for every $\beta>0$. Otherwise $\Delta(a,b)>0$ for all sufficiently small positive $\beta$ and all sufficiently large finite $\beta$. In this case let $r+2$ be the smallest size of a circuit containing both marks. As $\beta\downarrow0$,
\begin{equation}\label{eq:hot}
 \Delta(a,b)=\beta^{2r}
 \sum_{\substack{C\text{ circuit},\ A,B\in C\\ |C|=r+2}}
       \ \prod_{e\in C\cap E}\sigma_e^2
 +O(\beta^{2r+2}).
\end{equation}
As $\beta\to\infty$, $\Delta(a,b)=K(a,b)/\beta+O(\beta^{-2})$ with $K(a,b)>0$ given by \eqref{eq:wall} below. The thresholds can be chosen simultaneously for all marks in a fixed system.
\end{theorem}

The two limits use different consequences of connectivity. A shortest circuit leaves an independent set of interactions when its marks are deleted. This gives the coefficient in \eqref{eq:hot} after cancellation of all smaller supports. A minimal flip changing both marks gives a tie between two ground states on a set of positive surface measure. We give the linear algebra behind both assertions first.

\section{Circuits and minimal flips}

For $h\in V$ write $D(h)=\{e\in E:v_e\cdot h=1\}$. A nonzero flip $h$ is \emph{minimal} if no nonzero $k$ has $D(k)\subsetneq D(h)$. This tests only the physical interactions. Spanning makes $h\mapsto D(h)$ injective.

\begin{lemma}\label{lem:structure}
The following conditions are equivalent.
\begin{enumerate}
\item A circuit contains $A$ and $B$.
\item Some $F\subseteq E$ has $\sum_{e\in F}v_e=a+b$ and $a\notin\spn\{v_e:e\in F\}$.
\item A minimal flip $h$ has $a\cdot h=b\cdot h=1$.
\end{enumerate}
When they fail, the physical columns split into direct summands with $a$ and $b$ in separate summands. A smallest $F$ in the second condition is precisely the physical part of a shortest circuit in the first.
\end{lemma}

This is a form of the circuit and cocircuit description of matroid components \cite[Ch.~4]{Ox}. Direct sums also describe binary code decompositions \cite{KD}. The argument below keeps track of which labels enter the minimality test.

\begin{proof}
Removing both marks from a circuit gives a set as in condition 2, since representing $a$ would give a smaller dependence. Conversely, remove zero-sum subsets from such an $F$ until it is independent. The sum stays $a+b$ and the remaining set still spans neither $a$ nor $b$. Adding the two marks gives a circuit, since the independent set represents $a+b$ uniquely. This proves the assertion about shortest circuits, including $F=\varnothing$ for $a=b$.

Choose a basis $I$ among the physical labels. Form a bipartite graph between $I$ and the remaining labels, including $A,B$. Join each remaining label to the basis elements in its unique expansion. The components split the basis into disjoint parts, and each column belongs to the span of its part. Zero columns can be discarded. Every dependence splits over these subspaces, so a circuit stays in one component. The bits $v_i\cdot h$ for $i\in I$ specify $h$ uniquely. A minimal flip must have all its nonzero bits in one component, since restricting to any one occupied component retains exactly its part of the support. Thus either condition 1 or condition 3 puts the marks in the same component.

In that component take a shortest path
\[
 A,\ i_1,\ e_1,\ i_2,\ e_2,\ \ldots,\ e_{k-1},\ i_k,\ B
\]
with $i_j\in I$ and internal $e_j$ physical, allowing just one basis vertex. Set the basis bits of $h$ to one on this path and zero elsewhere. The path has no chord, so each endpoint sees one set bit and each $e_j$ sees exactly two. In particular $e_j\notin D(h)$. Any flip supported inside $D(h)$ must vanish off the path on the basis and have equal bits at $i_j,i_{j+1}$ for every $j$. Hence it is zero or $h$. This proves condition 3 with physical minimality.

Finally, the columns outside $D(h)$ span the hyperplane $h^\perp$ for any minimal flip. Otherwise their annihilator contains a nonzero $k\ne h$, giving a strictly smaller support by injectivity. Under condition 3 these columns therefore represent $a+b$ and cannot represent $a$. This proves condition 2.
\end{proof}

In the augmented matrix a cocircuit is a minimal nonempty support of a row combination. A flip changing both marks gives such a support exactly when it is minimal on $E$. Indeed a smaller physical support stays smaller after adding any subset of the two marks, and equality of physical supports determines the flip. Thus the common circuit test also asks for a common cocircuit.

\section{The first surviving high-temperature term}

For $S\subseteq E$ write $\Delta_S$ for \eqref{eq:gap} with only interactions in $S$, keeping the trace over all $x\in V$. Put $c=a+b$ and call $S$ a support of $d$ if $d\in\spn\{v_e:e\in S\}$. We claim
\begin{equation}\label{eq:vanish}
 \Delta_S=0\quad\text{if $S$ contains no $F$ as in Lemma~\ref{lem:structure}, condition 2.}
\end{equation}
A character outside the span has zero thermal mean, by translating $x$ by a vector annihilating the span and changing this character's sign. If $S$ fails to support $c$, it also fails to support at least one of $a,b$, giving the claim. If $S$ supports $c$ but fails to support $a$, any representation of $c$ in $S$ gives a forbidden $F$.

In the remaining case, all three columns belong to the span of $S$. Use a basis of this span as the first members of a basis of $V$. Under the uniform trace the corresponding spin bits are independent and fair, and the unused bits sum out. Apply Lemma~\ref{lem:structure} within the span of $S$, in its basis coordinates. The absence of $F$ separates the marks into different components. The Gibbs law factors over components because the exponent is additive in their disjoint bit sets. The coupling families are independent too, so $R_a$ and $R_b$ are independent under the joint law. This proves \eqref{eq:vanish}, including the all-temperature vanishing assertion for $S=E$.

To isolate the leading supports use inclusion-exclusion,
\[
 d_S=\sum_{T\subseteq S}(-1)^{|S|-|T|}\Delta_T,
 \qquad \Delta_E=\sum_{S\subseteq E}d_S .
\]
Then $d_S=O(\beta^{2|S|})$. Indeed, replace $\beta$ by separate real parameters $t_e$ in the exponent. The averaged gap is even in each by Gaussian symmetry. It is smooth to any fixed order. Differentiating a thermal mean with respect to an interaction strength gives a covariance with a bounded character. Iterating produces finite sums of products of bounded moments, with only integrable Gaussian factors from differentiation in $t_e$. This justifies differentiating through the averages. Evaluate at $t_e=\beta$ on $T$ and zero elsewhere. The alternating sum cancels every Taylor monomial missing a variable from $S$. Each surviving exponent on $S$ is even and positive, so Taylor's theorem through degree $2|S|-1$ gives the bound for nonempty $S$. The empty case is immediate.

By \eqref{eq:vanish}, only sets containing a witness $F$ contribute. At size $r$ these are exactly the minimizing sets $F$ in Lemma~\ref{lem:structure}, with $d_F=\Delta_F$. Each such $F$ is independent, so under its Gibbs law the interaction signs are independent with means $\tanh(\beta\sigma_e G_e)$. Their product is $\chi_c$, while $\chi_a$ has mean zero. Thus
\[
 d_F=\prod_{e\in F}\E\tanh^2(\beta\sigma_e G_e)
     =\beta^{2r}\prod_{e\in F}\sigma_e^2+O(\beta^{2r+2}),
\]
using $\tanh^2 t=t^2+O(t^4)$ with a global remainder bound. This also gives $d_\varnothing=1$ when $a=b$. Summing proves \eqref{eq:hot}.

\section{Ground-state ties}

For $x\ne y$ put $d_{xy}=\|s_x-s_y\|>0$, and write $H_{xy}=(s_x-s_y)^\perp$ in $\R^E$. The open part of the tie hyperplane where precisely $x,y$ maximize the score is
\[
 W_{xy}=\{w\in H_{xy}:w\cdot s_x>w\cdot s_z\text{ for all }z\ne x,y\}.
\]
For $m=|E|$ write $\phi_m(w)=(2\pi)^{-m/2}\exp(-\|w\|^2/2)$. With Euclidean surface measure $dS$ on $H_{xy}$, counting measure in dimension zero, our coefficient is
\begin{equation}\label{eq:wall}
 K(a,b)=8\!
 \sum_{\substack{\{x,y\}\subset V,\ x\ne y\\a\cdot(x+y)=b\cdot(x+y)=1}}
 \frac{1}{d_{xy}}\int_{W_{xy}}\phi_m(w)\,dS(w).
\end{equation}
The sum is over unordered pairs. The density retains its ambient normalization.

The relation between these walls and minimal flips is the edge criterion for binary codeword polytopes of Barahona and Gr\"otschel \cite{BG}, stated in \cite[Theorem~4.1]{KG}. Here the code consists of the vectors $(v_e\cdot x)_{e\in E}$, and the map to $s_x$ is an invertible affine change of ambient coordinates. For completeness, let $h=x+y$. If $h$ is minimal, choose $w_e=(s_x)_e$ outside $D(h)$ and $w_e=0$ inside. Maximizers must agree with $x$ outside $D(h)$ in every interaction sign. By minimality and injectivity they are precisely $x,y$. Conversely, if $\varnothing\ne D(k)\subsetneq D(h)$ then
\[
 s_x+s_y=s_{x+k}+s_{y+k}.
\]
The right side uses two other states, ruling out a strict tie of just $x,y$ at the maximum. Thus $W_{xy}$ is nonempty exactly for minimal $h$. Since it is relatively open, nonemptiness gives positive surface integral.

\begin{lemma}\label{lem:pair}
For distinct $x,y$ in a fixed system,
\[
 \E_G[p_x(G)p_y(G)]
  =\frac{1}{\beta d_{xy}}\int_{W_{xy}}\phi_m(w)\,dS(w)
    +O(\beta^{-2}) \qquad (\beta\to\infty).
\]
\end{lemma}

\begin{proof}
Set $d=d_{xy}$ and $n_0=(s_x-s_y)/d$. Write $G=w+u n_0/(\beta d)$ with $w\in H_{xy}$. The Jacobian is $1/(\beta d)$, and the two Boltzmann weights have ratio $e^u$. Put
\[
 L(u)=\frac{e^u}{(1+e^u)^2},\qquad
 q_z=\frac{e^{\beta G\cdot s_z}}{e^{\beta G\cdot s_x}+e^{\beta G\cdot s_y}}
 \quad (z\ne x,y).
\]
Then $p_xp_y=L(u)(1+\sum_z q_z)^{-2}$. We replace the second factor by $\mathbf 1_{W_{xy}}(w)$.

To bound the error write $g_z(w)=w\cdot(s_x-s_z)$. Comparing the denominator with its larger term gives, for a fixed finite $C$,
\[
 \tfrac12 e^{-\beta g_z(w)-C|u|}
 \le q_z\le e^{-\beta g_z(w)+C|u|}.
\]
On $W_{xy}$ use $1-(1+t)^{-2}\le 2t$ for $t\ge0$. Off $W_{xy}$ choose a $z$ with $g_z\le0$ and use $(1+\sum q_z)^{-2}\le1/q_z$. Together these give
\[
 \left|(1+\textstyle\sum q_z)^{-2}-\mathbf 1_{W_{xy}}(w)\right|
 \le 2\sum_{z\ne x,y}\min\{1,\exp(C|u|-\beta |g_z(w)|)\}.
\]
No three distinct $s_x$ are collinear. In a coordinate where two differ, a point on their line can have an allowed coordinate value only at one of the two endpoints. Hence each $g_z$ is a nonzero linear form on $H_{xy}$ and has bounded density under the standard Gaussian there. For $m=1$ there is no third state. Since $\phi_m(G)\le\phi_m(w)$, the integrated error in this factor at fixed $u$ is $O((1+|u|)/\beta)$ by
\[
 \int_0^\infty\min\{1,e^{C|u|-\beta t}\}\,dt=(C|u|+1)/\beta.
\]
Multiplying by $L(u)$ and integrating costs a finite first moment. Replacing $\phi_m(G)$ by $\phi_m(w)$ in the wall term costs at most $\phi_m(w)u^2/(2\beta^2d^2)$ pointwise. Now $L$ has integral one, as the derivative of $e^u/(1+e^u)$, and a finite second moment. Including the Jacobian proves the formula.
\end{proof}

Let $I_a$ indicate $\chi_a(X)\ne\chi_a(Y)$. Since $R_a=1-2I_a$,
\[
 \Delta(a,b)=4\big(\E[I_a I_b]-\E[I_a]\E[I_b]\big).
\]
Each single expectation is $O(\beta^{-1})$ by Lemma~\ref{lem:pair} and finiteness. In the joint term each pair in \eqref{eq:wall} occurs in both orders. This gives $K(a,b)/\beta+O(\beta^{-2})$. Lemma~\ref{lem:structure} supplies exactly the criterion for a positive summand, by taking $x=0,y=h$ for a minimal flip changing both parities. There are finitely many marks in a fixed system, so both temperature thresholds can be chosen simultaneously. This proves Theorem~\ref{thm:main}.

\section{Graphs and a non-graphical example}

Let $H$ be a finite connected simple graph with free zero-field Ising spins and independent centered Gaussian edge couplings of positive variance. A nonempty even vertex set $U$ marks the product of its spins. Write $\partial F$ for the set of odd-degree vertices of an edge set $F$. For vertex sets, $+$ denotes symmetric difference.

\begin{corollary}\label{cor:graph}
Two marked sets $U,T$ give strict positivity in both regimes of Theorem~\ref{thm:main} exactly when the vertices can be partitioned into two connected sides with odd counts of each mark on each side. Otherwise the covariance vanishes for all $\beta>0$. For unit variances the coefficient in \eqref{eq:hot} counts the smallest forests $F$ with $\partial F=U+T$ containing no edge subset with boundary $U$.
\end{corollary}

\begin{proof}
Pin one root spin to $+1$. The global sign symmetry preserves all the even products, so this leaves their joint law unchanged. Delete the root coordinate from each edge incidence vector and from the two marked indicators. Paths to the root show that the edge columns span, and the deleted coordinate of any even set follows from parity.

A nonzero flip is a nonempty vertex set avoiding the root. Its physical support consists of all edges crossing to the complement. If one side is disconnected, the cut of any of its components is a proper nonempty subset of the cut, using the complement of the component as the flip if necessary. If both sides are connected, any flip using only crossing edges must be constant on each side. This proves the cut test by Lemma~\ref{lem:structure}. The sum of edge columns records the boundary. Independent edge sets are precisely forests, since a cycle sums to zero and every nonempty forest with at least one edge has a leaf. The coefficient follows from the same lemma.
\end{proof}

A spanning tree gives another way to test the criterion. Partition the edges into blocks by taking the equivalence relation generated by membership in a common simple cycle, with each bridge a block of its own. Represent each even mark by its unique edge subset of the tree, whose columns form a basis. Strict positivity at both ends holds exactly when the two subsets meet a common block. Indeed, in the bipartite graph of Lemma~\ref{lem:structure} before adding the marks, each non-tree edge joins the tree edges on its fundamental cycle. Conversely, each simple cycle stays in a component because it is a circuit. Thus components are precisely the blocks, and each mark joins the tree edges in its representation. On a tree the two subsets must share an edge.

For an example beyond graphs, take all seven nonzero columns in $\F^3$ once with unit variances. A simple graph of incidence rank three has at most six edges, since a connected component of rank $j$ has $j+1$ vertices. Here every two different states disagree on exactly four interactions, since a nonzero linear functional takes the value one four times. Every nonzero flip is therefore minimal. For distinct nonzero $a,b$, the single column $a+b$ gives the unique shortest witness, so $\Delta(a,b)=\beta^2+O(\beta^4)$. In this example the sign also follows at intermediate temperatures. Invertible changes of binary coordinates permute the interactions and act transitively on nonzero marks. Thus $Q$ takes one value $q$ on those marks and $\Delta(a,b)=q(1-q)$. Full thermal support gives $q<1$, and $q>0$ follows by continuity from a disorder realization with just the interaction $a$ nonzero.

For general connected binary systems the two asymptotic expansions leave the sign at intermediate temperatures undecided. Their constants depend on the system, so they give no temperature interval uniform in graph size.

\end{document}